\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ii}{\mathrm i}

\allowdisplaybreaks[1]
\date{}

\newcommand{\ind}{\mathbf 1}

\newcommand{\ww}{\mathbf w}

\newcommand{\PP}{\mathcal P}
\newcommand{\sS}{\mathcal S}
\title[Sampling periodic divisor sums]{Optimal residue sampling and linear differential identities for periodic divisor sums}
\hypersetup{pdftitle={Optimal residue sampling and linear differential identities for periodic divisor sums},pdfauthor={Rui Hao}}
\author{Rui Hao}
\dedicatory{\upshape This is the eighth paper in the series \emph{Complex Geometry of Integers}.}
\begin{document}
\begin{abstract}
We determine the dimension and the least sampling radius for sums of
dilates of higher divisor functions with periodic weights. An explicit
set of positive integers attains the minimum sample size and the minimum
radius simultaneously, even among tests that allow both signs.
For the divisor function counting ordered pairs of factors greater than
one, the two signs can carry different information. We separate the
finite polar part, compute the rank modulo rational functions by local
factors and determine all linear differential identities over $\C(z)$.
For period $12$ we classify the finite polar part for every dilation
bound. With dilations dividing $36$, the $108$ input functions span
a space of dimension $100$, while all positive residues have rank $97$.
The least two-sided sampling radius is $1980$. The minimum number of
negative points is four for $1980\le R<2340$ and three for $R\ge2340$,
where $R$ is the allowed radius. Both bounds are attained with $100$ samples.
\end{abstract}
\maketitle

\section{Introduction}
Let $\tau_h(n)$ count the ordered factorizations of $n$ into $h$
positive integers. Write $\tau=\tau_2$. The number of ordered
factorizations $n=uv$ with $u,v>1$ is
\begin{equation}\label{eq:proper}
 b(n)=\tau(n)-2+\ind_{n=1}.
\end{equation}
The change at $1$ has a visible effect on sampling. Define
$\psi_n(z)=(z-n)^{-1}+1/n$ for $n\in\Z\setminus\{0\}$ and put
\[
 B_{r,m}(z)=\sum_{\substack{n\ne0\\n\equiv r\pmod m}} b(|n|)\psi_n(z),
 \qquad (X_df)(z)=d^{-1}f(z/d).
\]
The obstruction to sampling on the positive integers alone already
appears in the identity
\begin{equation}\label{eq:negative4}
 B_{8,12}-2X_2 B_{4,6}+X_4 B_{2,3}=\psi_{-4}.
\end{equation}
Indeed, $X_d\psi_n=\psi_{dn}$, so the only possible residues are at
$4m$ with $m\equiv2\bmod3$. The residue is
$b(4|m|)-2b(2|m|)+b(|m|)$. For $|m|=2^j u$ with $u$ odd,
the divisor contribution vanishes by the second difference of
$(j+1)\tau(u)$. The constants cancel and the correction at $1$
leaves precisely $m=-1$. The normalization of the series makes this
an identity of functions.

We study these sums for fixed positive integers $q,D$ and independent
complex weights $\ww=(w_d)_{d\mid D}$ on $\Z/q\Z$. The dilation
indices are all positive divisors of $D$. For any nonzero signed
integer $n$ define
\begin{equation}\label{eq:T}
 T_h(n)\ww=\sum_{d\mid\gcd(|n|,D)}\tau_h(|n|/d)w_d(n/d),
 \qquad F_h(\ww;z)=\sum_{n\ne0}(T_h(n)\ww)\psi_n(z).
\end{equation}
Define $R(n)$ and $F_b$ by replacing $\tau_h$ by $b$. The residue
row retains the sign in the weight. A test reads one scalar residue
per chosen integer. Its radius is the largest absolute value of a
chosen integer. It determines the function if its values determine
the full sequence of residues. The weights themselves may have a kernel.

For fixed $h$ the identity
$\sum_{m\ge1}\tau_h(m)m^{-2}=\zeta(2)^h$ and the bound
$\psi_n(z)=O_K(|n|^{-2})$ for large $|n|$ on a compact set $K$
give locally uniform absolute convergence away from the indicated
poles. Regrouping and applying $X_d$ are therefore legitimate. A
function in either family vanishes exactly when all its residues
vanish. A function in the family is rational exactly when it has
only finitely many nonzero residues.

\subsection{Results}
Theorem~\ref{thm:sample} gives product formulas for the rank $L_h$
of the rows $T_h(n)$ and the least radius $R_h$. The same positive
sample of size $L_h$ realizes both minima. The construction specifies
the unit residues at some primes while allowing the valuations at
other primes to increase. A triangular change of basis accounts for
these increases.

For $b$, the positive rows need no longer span the negative ones.
Theorem~\ref{thm:separate} identifies the common infinite part with
the sum of the row spaces for $h=1,2$. We give a product formula for
their intersection in Proposition~\ref{prop:intersection}. If $L$ is
the resulting rank modulo rational functions, the span over $\C(z)$
of $1$ and all derivatives through order $m$ of the input functions
has dimension $1+(m+1)L$ (Theorem~\ref{thm:derivatives}).
Theorem~\ref{thm:finite} classifies all remaining rational functions
at period $12$. A finite integer determinant certifies both optimal
sampling bounds in an example where the two coefficient sequences
give different answers, as shown below.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
$q=12,\ D=36$ & Full rank & Positive rank & Least radius\\
\midrule
$\tau(n)$ &72&72&2592\\
$\tau(n)-2+\ind_{n=1}$ &100&97&1980\\
\bottomrule
\end{tabular}
\end{center}
Here full rank and positive rank refer to the spans over $\C$ of all
signed rows and of all positive rows, respectively.

For the second family, Theorem~\ref{thm:negative} also determines the
least number of negative points. Three single poles force the points
$-4,-12,-36$ at every feasible radius. A fourth point, $-1980$, is
necessary until the positive point $2340$ becomes available.

\subsection{Relation to Dirichlet series}
For $\operatorname{Re}s>1$ the positive data have Dirichlet series
\begin{equation}\label{eq:DS}
 \sum_{n\ge1}\frac{T_h(n)\ww}{n^s}
  =\sum_{d\mid D}d^{-s}\sum_{m\ge1}\frac{\tau_h(m)w_d(m)}{m^s}.
\end{equation}
For $h=1$ the inner series have periodic coefficients. The primitive
Dirichlet character basis theorem of Saias and Weingartner
\cite[Theorem PDCB]{saias} describes the module of these series over
the Dirichlet polynomials. For $h=2$ finite Fourier expansion of the
weights expresses the inner sums in terms of Estermann functions
$\sum_{m\ge1}\tau(m)\exp(2\pi\ii am/q)m^{-s}$, as in
\cite{bettin}. Our problem fixes the period and the allowed
dilations and measures the number and location of individual
coefficients required for an identity test. The proof works directly
with the coefficient rows, including those at primes dividing $qD$.

\section{Optimal sampling for periodic divisor weights}\label{sec:sampling}
Put $a_p=v_p(D)$, $k_p=v_p(q)$ and $m_p=\min(h-1,a_p)$.
We regard the group of units modulo $1$ as a singleton.

\begin{theorem}\label{thm:sample}
For the family $F_h$ in \eqref{eq:T}, the minimum number of scalar
residue evaluations is its dimension
\begin{equation}\label{eq:rankh}
 L_h=\prod_{p\mid q}
  \bigl(p^{k_p}+a_p\varphi(p^{k_p})+m_p\bigr)
       \prod_{\substack{p\mid D\\p\nmid q}}(a_p+1).
\end{equation}
The smallest possible radius is
\begin{equation}\label{eq:radius}
 R_h=Dq\prod_{p\mid q}p^{m_p}.
\end{equation}
A single set of $L_h$ positive integers of maximum $R_h$ realizes
both minima. There are weights whose residues vanish at every
$0<|n|<R_h$ and equal $1$ at $R_h$.
\end{theorem}

For example, $q=12$, $D=36$ and $h=2$ give
$L_2=(4+2\cdot2+1)(3+2\cdot2+1)=72$ and $R_2=36\cdot12\cdot6=2592$.
Thus even testing both signs through $2591$ can miss a nonzero
function. When $(q,D)=1$ the formulas reduce to $L_h=q\tau(D)$
and $R_h=qD$, and the weights themselves are determined.

\subsection{Local rows}
Write $\PP=\{p:p\mid qD\}$. At a fixed $p\in\PP$ use the abbreviations
$a=a_p$, $k=k_p$ and $m=m_p$. Let
\[
 H_h(x)=\binom{x+h-1}{h-1},\qquad \tau_h(p^j)=H_h(j)\quad(j\ge0).
\]
Index the local columns by $(b,r)$ with $0\le b\le a$ and
$r\in\Z/p^k\Z$. For $j\ge0$ and a unit $v$ modulo $p^k$ define
\begin{equation}\label{eq:local}
 A_{h,p}(j,v)_{b,r}=
 \begin{cases}
 H_h(j-b)\ind_{r\equiv p^{j-b}v\bmod p^k},& b\le j,\\
 0,& b>j .
 \end{cases}
\end{equation}
When $k=0$ the congruence is vacuous. Put
\begin{equation}\label{eq:precision}
 s_p(j)=\max(0,k-\max(0,j-a)),\qquad
 J_p=\begin{cases}a+k+m&k>0,\\a&k=0.\end{cases}
\end{equation}
Only the residue of $v$ modulo $p^{s_p(j)}$ is needed, since the
column with $b=\min(j,a)$ requires the greatest precision.
At each level $0\le j\le J_p$ choose one row per such unit class.

\begin{lemma}\label{lem:local}
The selected rows form a basis of the local row space $U_{h,p}$
of \eqref{eq:local}, of dimension
\[
 \ell_{h,p}=\begin{cases}
 p^k+a\varphi(p^k)+m& k>0,\\
 a+1&k=0.
 \end{cases}
\]
There is just one selected row at level $J_p$. Every row of higher
level has nonzero coefficient at this last row in the basis expansion.
\end{lemma}
\begin{proof}
For $k=0$ the first $a+1$ rows are lower triangular with diagonal
$H_h(0)=1$. The last coefficient for $j>a$ is $H_h(j-a)>0$.

Suppose $k>0$. For $0\le j<a+k$ the coordinate
$b=\min(j,a)$, $r=p^{j-b}v\bmod p^k$ is nonzero only on the chosen
row among the selected rows. Indeed $r\ne0$, its valuation determines
$j-b$, and the remaining unit determines $v\bmod p^{s_p(j)}$.
Such rows are independent and their span intersects the subspace
supported on $r=0$ only in zero. Their number is
\[
 (a+1)\varphi(p^k)+\sum_{\nu=1}^{k-1}\varphi(p^\nu)
      =p^k-1+a\varphi(p^k).
\]
For $j\ge a+k$ all entries are supported on $r=0$. The row reduces to
$(H_h(j),H_h(j-1),\ldots,H_h(j-a))$. Its span has dimension at most
$t=\min(h,a+1)=m+1$ by the polynomial degree and the number of
columns. Any $t$ distinct such rows are independent. Indeed, on the
first $t$ columns, triangular column operations replace the translates
by the backward differences
\[
 \nabla^\ell H_h(x)=\binom{x+h-1-\ell}{h-1-\ell},\quad
 0\le\ell<t,\qquad \nabla H_h(x)=H_h(x)-H_h(x-1).
\]
Dividing by $\prod_{i=1}^{h-t}(x+i)$ gives polynomials of successive
degrees $t-1,\ldots,0$. Evaluation at $t$ distinct levels is invertible
and the common factor never vanishes there. Thus the first $t$ rows
in this range form a basis. Replacing the last one by any later row
again gives a basis, proving the last assertion.
\end{proof}

\subsection{From local to global coordinates}
The columns of $T_h(n)$ are indexed by $(d,r)$, $d\mid D$ and
$r\bmod q$. For $b_p=v_p(d)$, perform the fixed column permutation
\begin{equation}\label{eq:perm}
 (d,r)\longmapsto
 \left(b_p,\frac d{p^{b_p}}r\bmod p^{k_p}\right)_{p\in\PP}.
\end{equation}
Each multiplier is a unit at its own prime, so the Chinese remainder
theorem gives a bijection. Put $j_p=v_p(|n|)$, $v_p^*=n/p^{j_p}$
and $n^\circ=|n|/\prod_{p\in\PP}p^{j_p}$. In the new coordinates
\begin{equation}\label{eq:tensor}
 T_h(n)=\tau_h(n^\circ)
         \bigotimes_{p\in\PP}A_{h,p}(j_p,v_p^*).
\end{equation}
In fact $d\mid n$ is equivalent to $b_p\le j_p$ for all $p$,
and $n/d$ in the new residue coordinate is $p^{j_p-b_p}v_p^*$.
Multiplicativity gives the scalar in \eqref{eq:tensor}. Thus both
signs of $n$ give rows in $\bigotimes_p U_{h,p}$, whose dimension
is \eqref{eq:rankh}.

\subsection{Realizing a basis inside the optimal interval}
For each tuple $0\le j_p\le J_p$ define
\[
 B=\prod_{p\in\PP}p^{j_p},\qquad
 M=\prod_{p\in\PP}p^{s_p(j_p)},\qquad
 E=\prod_{\substack{p\in\PP\\s_p(j_p)=0,\ j_p<J_p}}p .
\]
For each unit class $u\bmod M$, choose the unique $1\le v\le ME$
satisfying
\begin{equation}\label{eq:crt}
 v\equiv u\pmod M,\qquad v\equiv1\pmod E,\qquad n=Bv.
\end{equation}
The last equality defines the proposed sample. At primes with positive
precision we have $j_p+s_p(j_p)\le J_p$. For $p\mid E$ we have
$j_p+1\le J_p$. Consequently $n\le BME\le\prod_p p^{J_p}=R_h$.

\begin{proof}[Proof of Theorem~\ref{thm:sample}]
When $qD=1$ the sample $\{1\}$ suffices. Otherwise, at primes of positive
precision the valuation of $n$ is exactly $j_p$, and its unit part
modulo $p^{s_p(j_p)}$ is $(B/p^{j_p})u$. As $u$ varies, these classes
run through all prescribed local choices once. At the primes dividing
$E$ the valuation is again exact. Each pair of a tuple and a unit
class therefore specifies one tensor basis row.

At the remaining primes $j_p=J_p$, and $v$ may raise the valuation.
Lemma~\ref{lem:local} expresses the actual row at each such prime as
a nonzero multiple of its last basis row plus earlier rows. In the
tensor expansion all terms other than the prescribed one have strictly
smaller sum of levels. The factor $\tau_h(n^\circ)$ is positive.
Ordering by the sum of levels gives a triangular matrix with nonzero
diagonal. The samples are consequently distinct and form a basis of
the whole tensor product. The tuple of last levels gives $n=R_h$.
Dimension now proves the cardinality lower bound.

For each $p$ take the functional on $U_{h,p}$ equal to $1$ at its
last basis row and zero at all others. Their tensor product extends
to the full row space, where pairing with a column gives weights
after undoing \eqref{eq:perm}. If $0<|n|<R_h$ some valuation is less
than $J_p$, so the pairing is zero. At $n=R_h$ it equals $1$.
This proves the lower bound for the radius with either sign allowed.
\end{proof}

\section{Separating the infinite and finite parts}\label{sec:separate}
For $d\mid D$ let $J_{\pm d}\ww=w_d(\pm1)$. Write $\sS_h$ for
the span of all $T_h(n)$ and put $\sS=\sS_1+\sS_2$, $L=\dim\sS$.
By \eqref{eq:proper},
\begin{equation}\label{eq:R}
 R(n)=T_2(n)-2T_1(n)+
 \begin{cases}J_n& |n|\mid D,\\0&|n|\nmid D.\end{cases}
\end{equation}
The family $F_b$ has the $q\tau(D)$ generators $X_d B_{r,q}$
with $d\mid D$ and $0\le r<q$.

\begin{theorem}\label{thm:separate}
The span of $R(n)$ for $n>0$ is
$\sS+\operatorname{span}\{J_d:d\mid D\}$. For $n\ne0$ it is
$\sS+\operatorname{span}\{J_d,J_{-d}:d\mid D\}$. A function
$F_b(\ww;z)$ is rational precisely when every row of $\sS$
annihilates $\ww$. In that case
\begin{equation}\label{eq:tail}
 F_b(\ww;z)=\sum_{d\mid D}\big(w_d(1)\psi_d(z)+w_d(-1)\psi_{-d}(z)\big).
\end{equation}
In particular the image of this family modulo $\C(z)$ has dimension
$L$ over $\C$.
\end{theorem}
\begin{proof}
Fix $n>0$ and set $t=1+qDn$. Then $(t,qDn)=1$ and $t\equiv1\bmod q$.
For $k\ge1$ we have $nt^k>D$ and
\begin{equation}\label{eq:progression}
 R(nt^k)=\tau(t^k)T_2(n)-2T_1(n).
\end{equation}
Indeed, the admissible divisors of $D$ do not change and neither do
the classes $n/d\bmod q$. The function
$\tau(t^k)=\prod_{p\mid t}(1+kv_p(t))$ is strictly increasing for
positive $k$. Any two distinct positive $k$ therefore separate
$T_1(n)$ and $T_2(n)$, even after any fixed initial segment of the
positive data is discarded. Theorem~\ref{thm:sample} puts the
negative rows of each $T_h$ in the positive span. Equation
\eqref{eq:R} now gives the two spans and shows that finite support
is equivalent to annihilation by $\sS$. Regrouping gives
\eqref{eq:tail}. The last assertion follows by rank and nullity.
\end{proof}

\subsection{A local formula for the joint rank}
The permutation \eqref{eq:perm} works for both $h=1$ and $h=2$.
At a prime $p\mid qD$ put $I_p=\dim(U_{1,p}\cap U_{2,p})$.
Write $x_+=\max(x,0)$ for real $x$.

\begin{proposition}\label{prop:intersection}
With $a=v_p(D)$ and $k=v_p(q)$, the local intersection has dimension
$I_p=\ell_{1,p}-\Delta_p$, where
\begin{equation}\label{eq:delta}
 \Delta_p=\begin{cases}
  0 & a=0\ \text{or}\ k=0,\\
  (a-1)_+ & a>0,\ k=1,\\
  a\varphi(p^{k-1})+p^{k-2}-1 & a>0,\ k\ge2.
 \end{cases}
\end{equation}
Consequently
\begin{equation}\label{eq:joint}
 L=L_1+L_2-\prod_{p\mid qD} I_p .
\end{equation}
\end{proposition}

\begin{proof}
The local assertion is immediate for $k=0$ or $a=0$, since both
spaces are then the entire coordinate space. Suppose $a,k>0$. For
$j<a+k$ write $s=s_p(j)$ and $l=\max(0,j-a)=k-s$.
Denote the coefficients of a vector in the $U_{1,p}$ basis at this
level by $c_{j,v}$, with $v$ running over units modulo $p^s$.
At the distinguished coordinate of Lemma~\ref{lem:local}, the two
rows have entries $1$ and $l+1$. Thus the coefficients of a possible
$U_{2,p}$ expansion at the same level must be $c_{j,v}/(l+1)$.
The remaining basis rows, supported on $r=0$, span the constant
vectors in the column index $b$ for $h=1$, and the affine vectors
for $h=2$.

Consider first $k\ge2$. At a nonzero residue coordinate with
$j-b=l+i<k$, $i\ge1$, the difference between the two prescribed
expansions from level $j$ is $-i/(l+1)$ times the sum of the
$c_{j,v}$ over a class modulo $p^{s-i}$. No other level contributes
there, because $j=b+v_p(r)$. For $1\le j\le a+k-2$ the coordinate
$i=1$ exists, and we must have
\begin{equation}\label{eq:unit-sum}
 \sum_{v\equiv u\bmod p^{s-1}} c_{j,v}=0
 \quad\text{for every unit }u\bmod p^{s-1}.
\end{equation}
These equations suffice at all smaller precisions by summation.
They also force the total coefficient of the level to vanish, so
its contribution to the difference at $r=0$ vanishes. Level $0$
has no discrepancy. At level $a+k-1$ the discrepancy at $r=0$
is a multiple of $a-b$ for $b<a$ and is zero at $b=a$.
It can therefore be absorbed by the affine vectors. The conditions
\eqref{eq:unit-sum} are independent because the groups of variables
are disjoint. Their total count is
\[
 a\varphi(p^{k-1})+\sum_{\nu=1}^{k-2}\varphi(p^\nu)
     =a\varphi(p^{k-1})+p^{k-2}-1.
\]

For $k=1$ the distinguished coordinates exhaust the nonzero
residues that occur. Set $C_j=\sum_v c_{j,v}$ for $0\le j\le a$.
At $r=0$ the discrepancy, up to sign, is the vector
$\sum_{j=1}^a C_j(j-b)_+$ indexed by $0\le b\le a$.
It is affine exactly when $C_1=\cdots=C_{a-1}=0$, as follows
by taking centered second differences at the interior indices.
This gives the middle case of \eqref{eq:delta}.

Finally, for each $p$ choose a basis of the intersection, extend it
separately to bases of the two local spaces, and extend their union
to the ambient space. The induced tensor basis shows that the
intersection of the two tensor products is the tensor product of
the intersections. By \eqref{eq:tensor} and Theorem~\ref{thm:sample}
both full tensor products are attained. This gives \eqref{eq:joint}.
\end{proof}

\section{Linear differential identities over the rational functions}
Choose $L$ input columns independent in a row basis matrix of $\sS$.
Let $G_1,\ldots,G_L$ be their functions $X_dB_{r,q}$. The matrix
can be built from the two positive sampling sets of
Theorem~\ref{thm:sample}. Any other input column is a constant
linear combination of the chosen columns on $\sS$. Subtracting this
combination at the function level gives the explicit rational
remainder \eqref{eq:tail}.

\begin{theorem}\label{thm:derivatives}
The functions $1$ and $G_i^{(j)}$, $1\le i\le L$, $j\ge0$,
are linearly independent over $\C(z)$. For every $m\ge0$, the
$\C(z)$-rank of $1$ together with all original inputs and their
derivatives through order $m$ is $1+(m+1)L$.
\end{theorem}
\begin{proof}
Assume a finite relation and clear denominators. If it involves any
$G_i$, take the highest derivative order $j$ and let $P_i(z)$ be
its polynomial coefficients. At a positive integer $N$, the coefficient
of $(z-N)^{-j-1}$, divided by $(-1)^j j!$, gives
\[
 \sum_{i=1}^L P_i(N)R_i(N)=0 ,
\]
where the subscript denotes a chosen column. With
$P_i(z)=\sum_{\ell=0}^s c_{i,\ell}z^\ell$ use $N=nt^k$ from
\eqref{eq:progression}. For each fixed $n>0$ we obtain
\begin{equation}\label{eq:exp-poly}
 \sum_{\ell=0}^s n^\ell t^{k\ell}
 \left(\tau(t^k)\sum_i c_{i,\ell}T_{2,i}(n)
               -2\sum_i c_{i,\ell}T_{1,i}(n)\right)=0.
\end{equation}
The parentheses are polynomials in $k$. Divide by $t^{ks}$ and
let $k\to\infty$. The top polynomial tends to zero, so it vanishes
identically. Descending in $\ell$ shows that every parenthesis is
zero. Since $\tau(t^k)$ is nonconstant, each coefficient vector
$(c_{i,\ell})_i$ is annihilated by both sets of positive rows.
Independence of the selected columns forces all $P_i$ to vanish,
a contradiction. A remaining polynomial multiplying $1$ is zero
as well. Differentiating the rational remainders above gives the
claimed rank for all inputs.
\end{proof}

Thus one can test a linear differential identity by substituting the
column decompositions, differentiating and comparing rational
coefficients. The restriction to linear relations matters. For example,
write $B=B_{0,1}$, $J=\psi_1+\psi_{-1}$, and
$E=\sum_{n\ne0}\psi_n=\pi\cot(\pi z)-1/z$. Then
\begin{align*}
 W&=B_{0,2}-2X_2B+X_4B+2X_2J-X_4J\\
  &=2(X_2-X_4)E=-\frac{\pi}{2}\tan\frac{\pi z}{4}.
\end{align*}
Indeed, on even integers the divisor series is obtained from the
full divisor series by $2X_2-X_4$, by the prime power formula at $2$.
The constant sequence restricted to even integers gives $X_2E$,
and the correction at $\pm1$ disappears on restriction. The partial
fraction expansion of the cotangent gives the last equality. The
function $W$ has infinitely many poles and satisfies
$2W'+W^2+\pi^2/4=0$.

\section{All finite polar parts at period twelve}\label{sec:finite}
Fix $q=12$ and write $D=2^a3^\nu C$ with $(C,6)=1$. Let
$\epsilon_j=\ind_{j>0}$. In this case the three products in
\eqref{eq:joint} are
\begin{align*}
 L_1&=(4+2a)(3+2\nu)\tau(C),\\
 L_2&=(4+2a+\epsilon_a)(3+2\nu+\epsilon_\nu)\tau(C),\\
 \prod_{p\mid qD}I_p&=(4+a)(3+\nu+\epsilon_\nu)\tau(C).
\end{align*}
The ranks of the residue rows depend in addition on the possible
finite terms in \eqref{eq:tail}.

\begin{theorem}\label{thm:finite}
A basis of the rational functions in the family $F_b$ at period
$12$ consists of
\begin{align}
 &\psi_d,\ \psi_{-d} &&(d\mid D,\ 4\mid d),\label{eq:single}\\
 &\psi_d+\psi_{-d} &&(d\mid D,\ v_2(d)=1,\ 3\mid d).
 \label{eq:double}
\end{align}
Set $P=(a-1)_+(\nu+1)\tau(C)$ and $T=\epsilon_a\nu\tau(C)$.
The full dimension over $\C$ is $L+2P+T$, and the rank of all
positive residue rows is $L+P+T$.
\end{theorem}

\begin{proof}
Identity \eqref{eq:negative4} and its reflection give
$\psi_{-4}$ and $\psi_4$, since $-\psi_n(-z)=\psi_{-n}(z)$.
Applying $X_{d/4}$ gives \eqref{eq:single}. For the second family,
\begin{equation}\label{eq:pair}
 B_{6,12}-X_3 B_{2,4}-2X_2 B_{3,6}+2X_6B_{1,2}
     =2(\psi_6+\psi_{-6}).
\end{equation}
Only $n=6m$ with $m$ odd occur. Their residues equal
$b(6|m|)-b(2|m|)-2b(3|m|)+2b(|m|)$. The divisor terms cancel
by multiplicativity at $2$ and the unit terms leave $2\ind_{|m|=1}$.
Applying $X_{d/6}$ proves attainability. All the smaller periods
divide $12$ and each required dilation divides $D$.
The displayed functions are independent by their disjoint pole sets.

For necessity suppose $T_1(n)\ww=T_2(n)\ww=0$ for all $n>0$.
We first take $C=1$. In the following argument $v$ ranges over
positive representatives of the units modulo $12$. When evaluating
$T_2$ at $2^e3^jv$ we divide the equation by the common nonzero
factor $\tau(v)$.

At $n=3^jv$, $0\le j\le\nu$, the first equation at $j=0$ gives
$w_1(v)=0$. For $j\ge1$ subtract the first equation from the
normalized second equation to obtain
\[
 \sum_{i<j}(j-i)w_{3^i}(3^{j-i}v)=0 .
\]
Inductively the terms with $i\le j-2$ vanish, since their arguments
are $3$ or $9$ modulo $12$ and the previous steps have killed both
values. We conclude $w_{3^{j-1}}(3v)=0$ and then $w_{3^j}(v)=0$
by the first equation. Thus no odd $d$ contributes to \eqref{eq:tail}.

If $a\ge1$ take $n=2\cdot3^jv$ for $0\le j\le\nu$ and set, for $0\le i\le j$,
\[
 f_i=w_{3^i}(2\cdot3^{j-i}v),\qquad
 g_i=w_{2\cdot3^i}(3^{j-i}v).
\]
Subtracting twice the first equation from the normalized second one,
and retaining the first equation, gives
\begin{align}
 g_j&=\sum_{i<j}2(j-i)f_i+\sum_{i<j}(j-i-1)g_i,
 &\sum_{i\le j}(f_i+g_i)&=0. \label{eq:induct}
\end{align}
For $j=0$ we have $w_2(v)=0$. For $j\ge1$ every $f_i$ with $i<j$
has argument $6\bmod12$. Assume inductively that
$w_{2\cdot3^i}(3)=w_{2\cdot3^i}(9)$ for $i\le j-2$. The coefficient
of $g_{j-1}$ in the first equation vanishes, so $g_j$ is independent
of $v$. The second equation now says $f_j+g_{j-1}$ is independent
of $v$. Here $f_j$ depends only on $v\bmod3$ (as $v$ is odd), and
$g_{j-1}$ only on $v\bmod4$. These choices vary independently.
Each term is therefore constant, proving the induction hypothesis
at $i=j-1$ and the equality of the two unit values needed in
\eqref{eq:double}.

For general $C$, group the weights according to the factor $c\mid C$
in $d=c2^i3^j$. Induct over $c$ in increasing order, evaluating at
$n=cm$ with $(m,C)=1$. Only groups indexed by $c'\mid c$ occur.
For $c'<c$ the contribution is the corresponding group equation
at $(c/c')m$, already zero by induction. The group $c$ thus satisfies
both equations for $(m,C)=1$. They hold for all positive $m$. For given valuations at $2$ and $3$, the remaining unit factor can
be replaced by a representative in the same class modulo $12$ coprime
to $C$ by the Chinese remainder theorem. This only changes a nonzero
common factor in the second equation. Hence the argument for $C=1$
applies to each group, completing the necessity proof.

There are $P$ admissible indices in \eqref{eq:single} and $T$ in
\eqref{eq:double}. By Theorem~\ref{thm:separate}, vanishing of all
positive residues already forces the function to be rational.
Exactly the $P$ negative single poles are then invisible. The rank
formulas follow.
\end{proof}

\section{An optimal signed test for 108 inputs}\label{sec:example}
For $q=12$ and $D=36$, the joint rank is $L=56+72-36=92$.
The rational part has the eight basis functions
\[
 \psi_{\pm4},\quad\psi_{\pm12},\quad\psi_{\pm36},\quad
 \psi_6+\psi_{-6},\quad\psi_{18}+\psi_{-18}.
\]
The notation $\psi_{\pm d}$ here denotes two separate functions.
Thus $P=3$ and $T=2$. All positive residues miss precisely the
span of $\psi_{-4},\psi_{-12},\psi_{-36}$, while the full rank is
$100$. Theorem~\ref{thm:derivatives} gives $1+92(m+1)$ for the
linear rank over $\C(z)$ including $1$ and derivatives through order $m$.

\begin{corollary}\label{cor:100}
The minimum number of residues determining the family $F_b$ for
$q=12$, $D=36$ is $100$. Its least sampling radius is $1980$.
The following ordered list, read across rows, attains both minima.
\end{corollary}
\begin{center}
\small
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}rrrrrrrrrr@{}}
\toprule
4&-4&6&8&-8&9&-9&10&-10&12\\
-12&16&-16&18&-18&20&-20&24&-24&25\\
-25&27&-27&30&-30&36&-36&40&-40&48\\
-48&50&-50&54&-54&55&-55&60&-60&72\\
-72&75&-75&81&-81&90&-90&96&100&-100\\
108&-108&110&-110&120&-120&132&144&-144&150\\
-150&162&-162&165&-165&180&-180&216&220&-220\\
225&-225&240&270&288&300&-300&324&-324&330\\
-330&360&-360&432&450&-450&495&-495&540&648\\
660&-660&720&864&900&-900&990&-990&1980&-1980\\
\bottomrule
\end{tabular*}
\end{center}
\begin{proof}
The dimension gives the lower bound on cardinality. For the radius
consider $X_{36}B_{7,12}$. When $m\equiv7\bmod12$ and $|m|<55$,
the possibilities for $|m|$ are
$5,7,17,19,29,31,41,43,53$, all prime. Hence $b(|m|)=0$.
At $m=55$ one has $b(55)=2$, so the first nonzero residue occurs
at $1980$. The reflected input $X_{36}B_{5,12}$ first contributes
at $-1980$. These give independent obstructions on the open interval.

For sufficiency form the matrix with the listed rows and columns
$(d,r)$ ordered by $d=1,2,3,4,6,9,12,18,36$, then $r=0,\ldots,11$.
Its entries are $b(|n|/d)$ if $d\mid n$ and $n/d\equiv r\bmod12$,
and zero otherwise. Delete columns
\[
 45,\ 70,\ 81,\ 82,\ 92,\ 94,\ 105,\ 106
 \qquad\text{(numbered from zero)}.
\]
The resulting integer determinant is $2^{47}$. This finite calculation
is reproducible with the accompanying script \texttt{check\_divisor.py}.
For an alternative direct verification, start with the displayed
minor, previous pivot $u=1$ and sign $+1$. At each step move the
first nonzero entry of the first column to the top by a row swap
if needed, recording the sign change. With pivot $v=A_{11}$ replace
the matrix by
\[
 \bigl((v A_{ij}-A_{i1}A_{1j})/u\bigr)_{i,j>1},\qquad u\gets v.
\]
This is fraction-free Gaussian elimination \cite{bareiss}. The final
entry times the accumulated sign gives the stated determinant.
The rows are independent, so they span by Theorem~\ref{thm:finite}.
\end{proof}

\newpage
\subsection{The minimum number of negative samples}
The test in Corollary~\ref{cor:100} uses $44$ negative points.
We now minimize this number for each allowed radius, still with
$q=12$ and $D=36$.

\begin{theorem}[Negative samples]\label{thm:negative}
A set of residues at $0<|n|\le R$ can determine every function in
the family $F_b$ if and only if $R\ge1980$. The following table
gives the minimum number of negative points and lists the negative
points that every determining set must contain. In each case a set
of $100$ points attains the minimum.
\begin{center}
\upshape
\begin{tabular}{@{}lcl@{}}
\toprule
Allowed radius & Minimum & Required negative points\\
\midrule
$1980\le R<2340$ & $4$ & $-4,-12,-36,-1980$\\
$R\ge2340$ & $3$ & $-4,-12,-36$\\
\bottomrule
\end{tabular}
\end{center}
The rows at $1\le n\le R$ have rank $96$ in the first range and
$97$ in the second.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:finite} places each of $\psi_{-4},\psi_{-12},\psi_{-36}$
in the family. Each forces a sample at its unique pole.
For the fourth point consider $H=X_{36}B_{5,12}$. Its possible poles
through radius $2340$ are $36m$ with
\[
 m\in\{-55,-43,-31,-19,-7,5,17,29,41,53,65\}.
\]
Only $55=5\cdot11$ and $65=5\cdot13$ are composite among the absolute
values. Thus $H$ has residue $2$ at each of $-1980$ and $2340$ and
no other nonzero residue in this range. This rules out every radius
below $1980$ and forces the sample at $-1980$ whenever $1980\le R<2340$.

For both constructions take the following $96$ positive points,
reading across rows.
\begin{center}
\small
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}*{12}{r}@{}}
\toprule
4&6&8&9&10&12&14&15&16&18&20&24\\
25&27&28&30&32&35&36&40&42&45&48&50\\
54&55&56&60&64&65&66&70&72&75&81&84\\
90&96&100&105&108&110&120&126&130&132&135&140\\
144&150&162&165&168&180&192&195&198&210&216&220\\
225&240&252&260&270&288&300&315&324&330&360&378\\
384&390&396&420&432&450&495&504&540&576&585&630\\
648&660&720&756&780&864&900&990&1080&1170&1260&1980\\
\bottomrule
\end{tabular*}
\end{center}
Append $-4,-12,-36$ in that order and take $-1980$ as the last point.
With the column order and deletions of Corollary~\ref{cor:100}, the
determinant is $-2^{70}$. The script \texttt{check\_signs.py} verifies
this integer calculation. Hence these $100$ evaluations form a basis
of the dual of the function space.

On this $100$-dimensional function space the first $99$ evaluations
have a one-dimensional common kernel, spanned by $H$. The two
evaluations at $-1980$ and $2340$ agree on $H$, so their difference
lies in the span of the first $99$ rows. Replacing the last point
by $2340$ therefore leaves the determinant unchanged.

The positive rows in the two tests give the rank lower bounds $96$
and $97$. For the upper bounds, the three single-pole functions
vanish under every positive residue evaluation. For $R<2340$, the
same holds through radius $R$ for $H$, which is independent of those
three functions by its pole at $-1980$. The dimension $100$ now gives
the asserted ranks.
\end{proof}

\subsection{An explicit obstruction at the larger radius}
The same $q,D$ give a longer delay for the unmodified weight $\tau$.
Write $K(z)=\sum_{n\ne0}\tau(|n|)\psi_n(z)$ and let
\[
 E_{p,k}=(k+1)X_{p^k}-kX_{p^{k+1}}\qquad(k\ge1).
\]
For $|n|=p^j u$ with $p\nmid u$, the residue of $E_{p,k}K$ is zero
if $j<k$. For $j\ge k$ it is
$((k+1)(j-k+1)-k(j-k))\tau(u)=\tau(|n|)$.
Thus $E_{p,k}$ applied to $K$ keeps precisely the multiples of $p^k$.
At distinct primes these restrictions combine by multiplicativity.

Consider the commuting operators
\begin{align*}
 U&=\tfrac12(9X_4 E_{2,1}-6X_2 E_{2,2}-X_4 E_{2,2}),\\
 V&=4X_9-2X_3 E_{3,1}-X_9 E_{3,1}.
\end{align*}
In $UVK$, interpret the product of the restriction operators applied to $K$ as a
periodic weight. The restrictions have period dividing $12$, and
each outside dilation divides $36$. Thus $UVK$ belongs to the
specified family. On expanding the operators using $X_aX_b=X_{ab}$,
one obtains $U=X_{32}$ and $V=X_{81}$. Hence
\[
 UVK=X_{2592}K.
\]
Every residue in $0<|n|<2592$ vanishes, and both endpoint residues
are $1$. This gives a concrete witness for the lower bound in
Theorem~\ref{thm:sample}.

For completeness, \eqref{eq:crt} gives the following $72$ positive
sampling points for this family, in increasing order.
\begin{center}
\small
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}rrrrrrrrr@{}}
\toprule
1&2&3&4&5&6&7&8&9\\
10&11&12&14&15&16&18&20&21\\
22&24&27&28&30&32&33&36&40\\
42&44&45&48&54&60&63&64&66\\
72&80&81&84&90&96&99&108&120\\
126&132&144&162&180&189&192&198&216\\
240&243&252&288&324&360&378&396&432\\
486&576&648&720&756&864&972&1296&2592\\
\bottomrule
\end{tabular*}
\end{center}

\subsection*{Reproducibility}
The script \texttt{check\_divisor.py} constructs the positive sample \eqref{eq:crt} and checks
its rank by integer elimination. It independently generates the signed
sample in Corollary~\ref{cor:100} by increasing absolute value, testing
the positive sign first. It verifies the determinant by two methods,
computes the two ranks after adjoining the unit evaluations to $\sS$,
and tests the local factors in \eqref{eq:delta}. The script \texttt{check\_signs.py}
counts ordered factorizations directly. It selects the positive rows
in Theorem~\ref{thm:negative} in increasing order, retaining each
row that raises the rank. It verifies both determinants and the
ranks on either side of each threshold by exact arithmetic. The
general formulas above use no computed ranks. Both scripts and
their outputs are included in \texttt{anc/}.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on recovering periodic divisor sums from residues and on the relation between arithmetic weights and poles.

OpenAI's ChatGPT and Codex assisted with proofs and computational checks, including the derivation and verification of the bounds on negative samples. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}